\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={One denominator prime for a finite list of inputs},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries One denominator prime for a finite list of inputs}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a recursive set of primes such that one
family of equations over localised number field orders
detects a prescribed computably enumerable set.
A norm condition determines solvability at all positive
integer inputs, including prime powers.
For any finite list of soluble inputs, a single prime
already gives dense sets of solutions for the whole list.
We obtain that prime by prescribing the residue and signs
of a generator of a prime ideal.
Over the corresponding subring of the rationals, the
noncomputable part of the quadratic problem can be
confined to split binary forms.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Can several soluble equations over a ring with infinitely
many allowed denominators be solved using just one common
prime? For the family below the answer is affirmative
for every finite list, even though every fixed finite
set of odd primes misses a positive proportion of the
prime inputs. Both assertions hold uniformly across
the indicated number field orders.

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} established the classical
Diophantine representation theorem. Sun and
Xie~\cite[Theorem~1.1]{SX} studied the number of
ordinary integer unknowns. Koymans and Pagano~\cite{KP22}
established undecidability for infinite rings finitely
generated over \(\Z\). The orders before localisation
are in that class. Our construction allows infinitely
many denominator primes and fixes the shape of the equation.
Miller~\cite{RM19} studied the complexity of Hilbert's
tenth problem over subrings of the rationals by varying
the inverted primes. The distinction here is between
a whole recursive set of denominators and one prime
selected after a finite list has been specified.

\begin{definition}\label{def:family64}
Fix a computably enumerable set \(W\subseteq\mathbb N\) with
infinite complement, and let \(\ell_i\) be the \(i\)-th odd prime,
starting with \(\ell_0=3\). Use the equations
\begin{equation}\label{eq:family64}
 (2+mQ_n(z))Y=1,\qquad
 Q_2=z_1,\quad Q_n=z_1z_2+\sum_{j=3}^{n-1}z_j^2\quad(n\ge3).
\end{equation}
Here \(m\) is a positive integer, and the number of unknowns
including \(Y\) is \(n\).

\end{definition}

\begin{restated}{th:field64}
There are a computable strictly increasing sequence of primes
\(b_i\equiv1\bmod\ell_i\) and an infinite recursive set \(S\) of
odd rational primes, disjoint from the sequence, with the
following properties. For every number field \(K\) of degree
\(h\), every order \(\mathcal O\) of \(K\) and every \(n\ge2\),
solubility of~\eqref{eq:family64} over \(\mathcal O[S^{-1}]\)
is equivalent to
\[
 m\text{ odd},\qquad
 \text{for every }i\text{ with } b_i\mid m,\quad
                 i\in W\ \text{or}\ \ell_i\mid h .
\]
For any finite nonempty list of accepted moduli over this field
there are infinitely many \(q\in S\) such that, for every modulus
on the list and every \(n\ge2\), the points over
\(\mathcal O[1/q]\) are Zariski dense. Each equation even has
a point with \(z_j\in\mathcal O\) and
\(Y\in q^{-1}\mathcal O\setminus\mathcal O\).

One may take \(S\) of relative density zero with membership
decidable in deterministic polynomial time. Alternatively,
given any nondecreasing unbounded computable
\(B\colon\mathbb N\to\mathbb N\), one may require
\(\#(S\cap[1,x])\le B(x)\) and
\(\sum_{q\in S}q^{-\eta}<\infty\) for every \(\eta>0\).
\end{restated}

For example take \(\theta^3=2\) and the order
\(\Z+7\Z[\theta]\). The element \(\alpha=541+11319\theta\)
satisfies \(\alpha-2=539(1+21\theta)\) and
\(N(\alpha)=541^3+2\cdot11319^3=2900533489939\),
a prime. Since \(539=7^2\cdot11\), the same
\(Y=1/\alpha\) works for \(m=7,49,77\) with
\(z_1=1,\ z_2=(\alpha-2)/m\) in three variables.
This illustrates the arithmetic of a common lift.
Figure~\ref{fig:norm64} shows why a single congruence
suffices for all the inputs.

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=2.2em]
 {(m_j)_j} \arrow[r] & {M=\operatorname{lcm}_j m_j}
 \arrow[r] & {\alpha\equiv2\bmod M\mathcal O}
 \arrow[r] & {q=N(\alpha)} \arrow[r] & {\mathcal O[1/q]}
\end{tikzcd}
\caption{The common prime is chosen after combining
the moduli. The lift has prime norm, so the inverse
of \(\alpha\) belongs to the last ring.}
\label{fig:norm64}
\end{figure}

Write \(R_S=\Z[S^{-1}]\). The following assertion also
uses the decision results for quadratic forms in the
accompanying manuscript~\cite{Full56}.

\begin{restated}{th:ray64}
For both choices in Theorem~\ref{th:field64} one can arrange
that the following hold over \(R_S=\Z[S^{-1}]\).
\begin{enumerate}
\item A single algorithm decides all integer-coefficient
quadratics in any number of unknowns except possibly when
the quadratic part has rank two and its nondegenerate
binary part splits over \(\Q\).
\item The latter problem has exactly the Turing degree of \(W\).
The same degree is attained by~\eqref{eq:family64} on prime
inputs for each fixed \(n\ge2\).
\end{enumerate}
\end{restated}

For example \(m=b_i\) in arity two gives
\((2+b_i z_1)Y=1\). The degree is \(h=1\) over
\(\Q\), so \(\ell_i\nmid h\) and the condition is
exactly \(i\in W\).
\section[One prime for any finite list]{One inverted prime for any finite list of soluble inputs}
\label{sec:field64}

We first prove the result for the equation in
\eqref{eq:family64}. A norm condition describes all
possible residues of a unit at once.

\begin{theorem}\label{th:field64}
There are a computable strictly increasing sequence of primes
\(b_i\equiv1\bmod\ell_i\) and an infinite recursive set \(S\) of
odd rational primes, disjoint from the sequence, with the
following properties. For every number field \(K\) of degree
\(h\), every order \(\mathcal O\) of \(K\) and every \(n\ge2\),
solubility of~\eqref{eq:family64} over \(\mathcal O[S^{-1}]\)
is equivalent to
\begin{equation}\label{eq:criterion64}
 m\text{ odd},\qquad
 \text{for every }i\text{ with } b_i\mid m,\quad
                 i\in W\ \text{or}\ \ell_i\mid h .
\end{equation}
For any finite nonempty list of accepted moduli over this field
there are infinitely many \(q\in S\) such that, for every modulus
on the list and every \(n\ge2\), the points over
\(\mathcal O[1/q]\) are Zariski dense. Each equation even has
a point with \(z_j\in\mathcal O\) and
\(Y\in q^{-1}\mathcal O\setminus\mathcal O\).

One may take \(S\) of relative density zero with membership
decidable in deterministic polynomial time. Alternatively,
given any nondecreasing unbounded computable
\(B\colon\mathbb N\to\mathbb N\), one may require
\(\#(S\cap[1,x])\le B(x)\) and
\(\sum_{q\in S}q^{-\eta}<\infty\) for every \(\eta>0\).
\end{theorem}

For a computably enumerable complete \(W\) with infinitely many
copies of every input, the family is therefore computably
enumerable complete at each fixed arity, even on prime inputs.
For the reduction take a copy with \(\ell_i>h\). This is uniform
in the field and the order. In particular this gives a single
test in three and in four variables. These hypersurfaces are
smooth, geometrically integral and rational over \(\Q\), and
for \(n\ge3\) have no geometric product decomposition into
positive-dimensional factors, by the argument of
Theorem~37.4 of~\cite{Full56}. The prime \(q\) can depend on
the finite list. No undecidability for one fixed finite set of
denominator primes is inferred.

\subsection{Prescribing the images of units}

For a prime \(b_i\) as above write
\(H_i=(\mathbb F_{b_i}^{\times})^{\ell_i}\). In addition to
\(b_i\equiv1\bmod\ell_i\) require \(2\bmod b_i\notin H_i\).
The determinant of multiplication by \(a\in\mathcal O\) on
the integral lattice of the order is \(N_{K/\Q}(a)\). In
particular the norm modulo any integer \(m\) depends only on
\(a\bmod m\mathcal O\), and the class is a unit precisely
when this determinant is invertible modulo \(m\). At modulus one all residue and
invertibility tests are vacuous.

\begin{lemma}\label{lem:image64}
The two versions of \(S\) can be constructed so as to satisfy
the following conditions.
\begin{enumerate}
\item If \(i\notin W\), every \(q\in S\) reduces into \(H_i\).
\item Let \(K,\mathcal O\) be as above, and let \(a\in\mathcal O\)
be a unit modulo \(m\mathcal O\). Suppose
\begin{equation}\label{eq:norm64}
 N_{K/\Q}(a)\bmod b_i\in H_i
          \qquad(i\notin W,\ b_i\mid m).
\end{equation}
Then for infinitely many \(q\in S\) there exists
\(\alpha\in a+m\mathcal O\) with \(N_{K/\Q}(\alpha)=q\).
\end{enumerate}
Consequently, when \(m\) is supported outside \(S\),
\eqref{eq:norm64} describes exactly the image of the localised
unit group in \((\mathcal O/m\mathcal O)^\times\).
\end{lemma}

\begin{proof}
We use the prime ideal theorem in ray classes
\cite{MilneCFT,TZ}. For any prescribed invertible residue
modulo \(M\mathcal O_K\), there are infinitely many totally
positive integral elements of that residue whose norm is
a rational prime. Indeed lift the residue to a totally positive
element, and take degree-one prime ideals in the narrow ray class
of its principal ideal. The higher residue degrees contribute
only \(O_K(\sqrt x)\) ideals of norm at most \(x\). Equality
of ray classes gives a generator of the required residue and
signs. The same argument works for the trivial modulus.

Choose a new \(b_i\) above all earlier choices, including every
prime already in \(S\), so that the earlier primes of \(S\)
reduce into \(H_i\). For clarity, with \(T\) the earlier primes of \(S\), put
\(L=\Q(\zeta_{\ell_i},t^{1/\ell_i}:t\in T)\).
This field is unramified at two since the polynomials
defining the roots are separable modulo two.
Thus \(X^{\ell_i}-2\) is Eisenstein at a place above two.
The splitting field \(L(2^{1/\ell_i})\) has a nontrivial
automorphism over \(L\) fixing none of the roots.
Chebotarev applied to its conjugacy class gives a
positive density of the required primes.
The search uses only finite residue tests. We may also take
\(b_i>2^{2^i}\).

At stage \(i\) introduce \(b_i\) and use a finite increasing
approximation \(W_i\) to \(W\). Call a current index \(j\)
protected if \(j\le i,\ j\notin W_i\). Dovetail all tuples
\((K,\mathcal O,m,a)\) as in the lemma, giving each tuple
attention at infinitely many stages. Such a listing can use
integral bases and full-rank sublattices containing \(1\)
and closed under multiplication. Consider the tuple only
once \(b_i>m\), and then request a prime if the norm test
holds at the protected \(b_j\mid m\). A tuple satisfying
\eqref{eq:norm64} eventually passes this finite test at
every visit.

We explain why each request is possible. Choose \(f\ge1\)
with \(f\mathcal O_K\subseteq\mathcal O\), and write
\(f=f_1 f_2\) with \(f_1\) supported on primes of \(m\)
and \((f_2,m)=1\). Prescribe
\[
  \alpha\equiv a\bmod mf_1\mathcal O_K,\qquad
  \alpha\equiv1\bmod f_2\mathcal O_K
\]
and impose residue one at every protected \(b_j\nmid mf\).
The first residue is invertible by the norm test for
invertibility modulo \(m\). These conditions force
\(\alpha\in a+m\mathcal O\). In fact at the primes of \(m\)
the first condition puts \((\alpha-a)/m\) in the local order,
and elsewhere \(m\) is a unit and \(\alpha\) is in the
local order by the second condition or by maximality.
Equivalently one may check these inclusions by localising
the finite lattice quotient \(\mathcal O_K/\mathcal O\).
At every protected \(b_j\) the resulting norm lies in \(H_j\).
The ray class argument therefore supplies arbitrarily large
qualifying rational primes \(q\). We can find one by enumerating
\(\alpha\) and testing its norm, with any prescribed lower bound.

For later use we allow an additional kind of request, described
below, always subject to the same protected tests. At each request
put into \(S\) only odd primes larger than all earlier choices,
distinct from all current markers and having residue in \(H_j\)
for every protected \(j\). For the sparse version use one
qualifying prime per request. For the \(k\)-th addition, \(k\ge1\),
impose also \(q>2^{k^2}\) and \(B(q)\ge k\).
For the polynomial-time version use the intervals of bit lengths
of Lemma~37.6 of~\cite{Full56}. Write the lower bound and the
list of protected tests before opening an interval. Search for
one prime meeting the full request with bit length larger than
the starting clock value. Close at a clock value at least its
bit length. Include all primes in this interval passing the
lower bound and protected tests, and enumerate the resulting
finite set before proceeding. Membership on a binary input of
length \(l\) requires only the first \(l\) machine steps,
primality testing~\cite{AKS} and modular exponentiations on
the recorded list. There is no ray class search in this test.

Both versions give the first assertion by the choice of the
markers and the protected tests, and the second by the repeated
requests. For any
finite set of indices outside \(W\), the upper density of \(S\)
is at most the product of the corresponding \(1/\ell_i\),
by the Chinese remainder theorem and the prime number theorem
in progressions. This proves density zero. Finally the norm
of a localised unit is a signed product of powers of primes
in \(S\), and \(-1\in H_i\) since \(\ell_i\) is odd. This proves
necessity of~\eqref{eq:norm64} when reduction is defined.
Conversely a lift with norm \(q\) becomes a unit already in
\(\mathcal O[1/q]\), since \(q/\alpha\in\mathcal O\) by the
characteristic polynomial of multiplication.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:field64}]
At an even modulus the equation would make \(2\) a unit, which
is impossible by taking norms. For any \(b_i\mid m\)
with \(i\notin W\), reduce the norm of
\(2+mQ_n(z)\) modulo \(b_i\). This gives \(2^h\in H_i\)
by the first assertion of Lemma~\ref{lem:image64}. Since the class of two has
order \(\ell_i\), we get \(\ell_i\mid h\).

Conversely take the least common multiple \(M\) of a finite
nonempty list passing~\eqref{eq:criterion64}. It passes the same
test. Apply the second assertion of Lemma~\ref{lem:image64} with \(a=2\), \(m=M\).
For each resulting \(\alpha\) and every \(m\) in the list use
\[
       Q_n(z)=(\alpha-2)/m,\qquad Y=1/\alpha .
\]
Realise the left hand side by \(z_1\) in arity two and by
\(z_1=1,\ z_2=(\alpha-2)/m\) with remaining entries zero
in higher arity. The norm gives \(Y\notin\mathcal O\) and
\(qY\in\mathcal O\).
For density keep \(q\) fixed and use all
\(\alpha^{1+j\varphi(M)}\), \(j\ge0\), still two modulo
\(M\mathcal O\). They are distinct by their norms.
For \(n\ge3\) vary \(z_1\) among powers of \(q\) and
\(z_3,\ldots,z_{n-1}\) freely in \(\mathcal O\), then solve
for \(z_2\) in \(\mathcal O[1/q]\). The level, \(z_1\)
and the free coordinates range over a product of infinite
sets on a rational open chart, proving density. For \(n=2\)
the infinitely many levels suffice.
\end{proof}

\begin{example}
For the single restriction \(b=7,\ \ell=3\) one has
\(H=\{1,-1\}\). In degree three the target \(2^3\) is
admissible even at an unactivated marker. Take
\(\theta^3=2\), \(\mathcal O=\Z[\theta]\) and
\(\alpha=9+14\theta\). We find
\[
 N(\alpha)=9^3+2\cdot14^3=6217,\qquad
 \alpha(81-126\theta+196\theta^2)=6217 .
\]
This is a prime congruent to one modulo seven. Thus \(z_1=1\),
\(z_2=1+2\theta\) and \(Y=(81-126\theta+196\theta^2)/6217\)
give a point in three variables at \(m=7\), with \(z_3=0\)
available in four variables. These points also work with
the order \(\Z+2\Z[\theta]\).
For a simultaneous calculation take
\(\mathcal O=\Z+7\Z[\theta]\) and \(\alpha=541+11319\theta\).
Its norm is the prime \(2900533489939\). Since
\(\alpha-2=539(1+21\theta)\), this one prime works at
\(m=7,49,77\). The examples check the arithmetic of lifts
without prescribing the output of the infinite construction.
\end{example}

\begin{corollary}\label{cor:finite64}
Given a finite set \(T\) of odd primes and a degree bound
\(d\ge1\), a set of input primes of positive relative density
has the following simultaneous properties. Every such input
is accepted over \(\mathcal O[S^{-1}]\) in all arities and
all number field orders. None is accepted in any arity over
\(\mathcal O[T^{-1}]\) for any order in degree at most \(d\).
\end{corollary}
\begin{proof}
Choose an odd prime \(\ell>d\). The Kummer construction in
Theorem~42.3 of~\cite{Full56} gives a Chebotarev set of positive
density of primes \(b\equiv1\bmod\ell\) where all members
of \(T\) are nonzero \(\ell\)-th powers and two is not.
Discard two and the markers \(b_i\), a set of density zero
by the size condition above. Equation~\eqref{eq:criterion64}
gives the first assertion. For the second, a localised unit
reducing to two modulo \(b\) would have norm reducing to
\(2^h\) in the group of \(\ell\)-th powers for \(1\le h\le d\).
This contradicts the order \(\ell\) of the class of two.
\end{proof}

\subsection{Separating the split binary part of a quadratic}

\begin{theorem}\label{th:ray64}
For both choices in Theorem~\ref{th:field64} one can arrange
that the following hold over \(R_S=\Z[S^{-1}]\).
\begin{enumerate}
\item A single algorithm decides all integer-coefficient
quadratics in any number of unknowns except possibly when
the quadratic part has rank two and its nondegenerate
binary part splits over \(\Q\).
\item The latter problem has exactly the Turing degree of \(W\).
The same degree is attained by~\eqref{eq:family64} on prime
inputs for each fixed \(n\ge2\).
\end{enumerate}
\end{theorem}

\begin{proof}
First consider any nontrivial quadratic character of modulus
\(M\). Choose a unit residue \(t\) of character \(-1\).
Raise \(t\) to the product of the \(\ell_i\) with \(b_i\mid M\).
This odd power keeps the character negative and puts the residue
in every required \(H_i\). By the second assertion of Lemma~\ref{lem:image64} over
\(\Q\) there are infinitely many \(q\in S\) in that residue.
Thus each quadratic field has an inert prime in \(S\). The query for a quadratic
field asks whether at least one prime of \(S\) fails
to split in that field. This settles the query for rank three in Theorem~38.1 of~\cite{Full56},
which also gives the decision in higher rank.

For the nonsplit binary part we now impose the extra requests
allowed in Lemma~\ref{lem:image64}. For every quadratic field
\(L\), rational modulus \(m\ge1\) and integral ideal \(I\)
prime to \(m\), request a split rational prime \(q\in S\)
with a prime \(\mathfrak q\) above it satisfying
\[
 [\mathfrak q/\sigma\mathfrak q]=[I/\sigma I]
\]
in the ray group of \(m\mathcal O_L\) and all real places,
where \(\sigma\) is the nontrivial automorphism. Schedule the
triples by dovetailing. At the time of a request write \(P\)
for the product of the finitely many protected markers.
We may replace \(I\) by an integral representative of its
ray class prime to \(mP\), using a prime ideal in that class.
For each protected \(b_i\) choose an integer \(r>0\) by the
simultaneous congruences
\[
     r\equiv N(I)^{(\ell_i-1)/2}\pmod{b_i},
\]
also requiring \(r\equiv1\) at the primes of \(m\) not dividing
\(P\). The ordinary ideal norm of \(rI\) then lies in every
protected subgroup since \(N(rI)=r^2N(I)\).
Choose a degree-one prime ideal in the narrow ray class of
\(rI\) modulo \(mP\), avoiding ramified primes and any given
finite list. Its rational norm \(q\) passes all protected
tests by the congruence of norms modulo \(P\).
Dividing the class by its conjugate cancels the rational
factor \(r\) and gives the requested identity modulo \(m\).
The test lists for the clock construction must include
the exclusion of all current markers, including the
unprotected ones. Every operation is effective by ray class arithmetic
\cite{CohenStevenhagen} or enumeration of the principal
multipliers with the indicated congruences. The polynomial
time membership test for \(S\) still uses only the rational
residue tests. The added request determines how long the
interval must stay open.

Here \(B_m\) is the image of \(a\mapsto a/\sigma a\)
on the narrow ray group and \(H_m\) is generated by
the ratios of split primes above \(S\) and their conjugates.
It follows that \(H_m=B_m\) for every quadratic field and
every modulus supported outside \(S\), in the notation of
Lemma~39.2 of~\cite{Full56}. The lemma gives a uniform
decision for nonsplit binary parts. The reductions preceding
\cite[(56)]{Full56} dispose of the radical and ranks zero and one.

For the remaining binary case, project onto the two rational
linear factors after completing the square. Clear denominators
to obtain
\[
          xy=N,\qquad x,y\in R_S,\qquad
                        (x,y)\bmod m\in C ,
\]
with \(N\in\Z\) and \(C\) a computable finite set of allowed pairs.
Indeed the inverse affine change imposes only two linear
divisibilities, and the primes of \(S\) can be dropped from
their moduli. For \(N=0\) test the two lines separately.
Otherwise write \(x=a u,\ y=b/u\) with \(ab=N\) in \(\Z\)
and \(u\in R_S^\times\). This exhausts the possibilities
by distributing the orders at primes outside \(S\) between
\(a,b\) and putting the remaining factors of \(N\) in \(b\).
The finite search over divisors and residues of \(u\) uses
only the oracle \(W\), by~\eqref{eq:norm64} with \(K=\Q\).
Conversely \(m=b_i\) in~\eqref{eq:criterion64} over \(\Q\)
detects \(i\in W\) in every arity. For arbitrary prime inputs
the same criterion gives the upper bound, since marker membership
is decidable by their strict increase.
\end{proof}

The finite checks in \path{checks/check_field64.py} concern
the norm example, the residue tests and the correction by a
rational factor in the quadratic case. They do not require a
computed list of primes from the infinite construction.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}